\documentclass[12pt]{article}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[letterpaper,top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Compact approximations and property (T) in tracial ultraproducts},pdfauthor={Zhenyu Sun}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\HS}{\mathrm{HS}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\U}{\mathcal U}
\newcommand{\HH}{\mathcal H}
\newcommand{\II}{\mathrm{II}_1}
\newcommand{\eps}{\varepsilon}
\newcommand{\C}{\mathbb C}
\newcommand{\Om}{\mathcal N}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\mathcal D}
\newcommand{\rr}{\mathcal R}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\one}{\mathbf 1}

\title{Compact approximations and property (T)\\ in tracial ultraproducts}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let~$M\subset\prod_\omega N_n$ be a property~(T) subfactor of a tracial ultraproduct of~$\II$ factors. We prove that~$M\subset\prod_\omega A_n$ for full matrix subalgebras~$A_n\subset N_n$ if and only if compact Markov maps on the~$N_n$ can be chosen to fix~$M$ in the limit. This answers Peterson's Problem~U.5 affirmatively when the~$N_n$ are copies of a factor with the Haagerup approximation property.

A weighted resolvent estimate controls the cost of localizing compact maps with overlapping marginal densities. We use it to construct central vectors in every relative commutant corner and combine them to recover the ambient trace.
\end{abstract}

\tableofcontents
\clearpage

\section{Introduction}

Suppose a factor~$M$ embeds into a tracial ultraproduct of factors~$N_n$. Even if~$M$ also embeds into an ultraproduct of matrices, one must still determine whether matrices \emph{inside the given coordinates} can approximate the specified copy of~$M$. Peterson's Problem~U.5~\cite{list} asks this question for a property~(T) subfactor of~$N^\omega$ when~$N$ has the Haagerup approximation property. The problem asks for finite-dimensional von Neumann subalgebras in the coordinates. We obtain full matrix subalgebras from a compact approximation criterion along the given embedding.

Unless otherwise stated,~$\omega$ is a free ultrafilter on~$\mathbb N=\{1,2,\ldots\}$. Inclusions are unital and traces are faithful, normal and normalized. We use~$\tau$ for the trace when the algebra is clear and write~$\|x\|_2=\tau(x^*x)^{1/2}$. The tracial ultraproduct~$\Om=\prod_\omega N_n$ is the quotient of the bounded product by the sequences with~$\lim_\omega\|x_n\|_2=0$. A Markov map is a normal unital completely positive trace-preserving map. Compactness of such a map refers to its implementation on~$L^2$. By the Schwarz inequality, Markov maps~$\Phi_n$ are~$2$-norm contractions and induce a map
\begin{equation*}
 \Phi^\omega((x_n)_\omega)=(\Phi_n(x_n))_\omega\,.
\end{equation*}
It is again Markov, since trace preservation implies normality here.

\begin{theorem}\label{criterion}
Let~$M$ be a property~{\rm (T)} subfactor of a tracial ultraproduct~$\Om=\prod_\omega N_n$ of~$\II$ factors. The following conditions are equivalent.
\begin{enumerate}
\item[\rm (i)] There are compact Markov maps~$\Phi_n$ on~$N_n$ such that the induced map~$\Phi^\omega$ fixes~$M$ pointwise.
\item[\rm (ii)] There are unital full matrix subalgebras~$A_n\subset N_n$ with~$M\subset\prod_\omega A_n$ inside~$\Om$.
\end{enumerate}
\end{theorem}

Every fixed unitary belongs to the multiplicative domain of~$\Phi^\omega$ by equality in the Schwarz inequality for it and its adjoint. Thus normality makes it enough in~{\rm (i)} to fix any generating family of unitaries. Such a family can be taken finite by Section~\ref{sec:corners}. The matrix sizes in~{\rm (ii)} may depend on~$n$.

\begin{corollary}\label{main}
Let~$N_n$ be~$\II$ factors with the Haagerup approximation property, and let~$M\subset\prod_\omega N_n$ be a property~{\rm (T)} subfactor. There exist unital full matrix subalgebras~$A_n\subset N_n$ such that
\begin{equation*}
 M\subset\prod_\omega A_n\subset\prod_\omega N_n\,.
\end{equation*}
\end{corollary}
\begin{proof}
For each~$n$ choose a compact Markov map moving unitary lifts of the fixed finite generating set by less than~$1/n$ in~$2$-norm. Theorem~\ref{criterion} applies. To see that these maps are available also in the subunital, subtracial definition of the Haagerup property, approximate the lifts and~$1$ to within~$1/(2n)$ in~$2$-norm. For a compact completely positive approximation~$\Psi$ put~$d=1-\Psi^*(1)$ and~$e=1-\Psi(1)$. The correction~$x\mapsto\tau(dx)e/\tau(e)$, omitted if~$e=0$, makes~$\Psi$ Markov since~$\tau(d)=\tau(e)$. It has rank at most one and~$2$-norm at~$x$ at most~$\|x\|_\infty\|e\|_2$.
\end{proof}

Taking~$N_n=N$ gives the assertion of Problem~U.5. Peterson proved the conclusion for free group factors under factoriality of the relative commutant~\cite[Theorem~1.3]{Pet}. His deformation argument also applies to factors admitting a weakly coarse malleable deformation under the same commutant hypothesis~\cite[Theorem~7.5]{Pet}. Corollary~\ref{main} uses the Haagerup approximation property and allows an arbitrary relative commutant. For the connection with coarse correspondences see~\cite[Theorem~3.5]{Pet}. In Section~\ref{sec:assembly} we construct the completely positive factorization directly from a vector realizing the ambient trace. The approximation result we invoke is Haagerup's theorem in the form of~\cite[Theorem~3.4]{Pet}.

\paragraph{Outline of the argument.}
For the maps in~{\rm (i)}, the operators~$T_n=\Phi_n^*\Phi_n$ are positive on~$L^2$. Their pointed vectors asymptotically commute with the lifts of a fixed Kazhdan set, but the correspondences need not be coarse. For~$t>0$ the operator~$(T_n-tI)_+$ has finite rank and so gives a vector in the coarse correspondence. The difficulty is to transfer almost centrality to this space while keeping mass away from projections of vanishing trace.

In Section~\ref{sec:select} we choose a list of maps at each coordinate. Each map is charged for overlap with its predecessors and assigned its own weight on the finite-rank part. Averaging the pointed vectors decreases their total energy by the spectral gap. Near maximality forces a corresponding small variance of the weighted finite-rank operators. Compressing the same list away from a small projection controls the mass those operators can place on it.

The weighted vectors might still converge to zero. Sections~\ref{sec:log} and~\ref{sec:local} rule this out. We localize each map where its marginal is large and the sum of earlier marginals is small. A telescoping estimate for resolvents controls the cost of these successive cutoffs. Two normalized copies of the localized map then give a competitor with enough trace to force a lower bound on the original spectral mass.

Finally, a central vector may see only part of the relative commutant. A finite return construction in Section~\ref{sec:corners} makes the argument available in every nonzero corner even when the initial Markov maps move the corner projection. Section~\ref{sec:assembly} combines the resulting vectors and proves Theorem~\ref{criterion}. Section~\ref{sec:applications} gives a uniform finite test, extends Theorem~\ref{criterion} and Corollary~\ref{main} to arbitrary ultrafilters and rules out property~(T) for intermediate algebras in the diagonal inclusions of Corollary~\ref{diagonal}.

\section{Compact maps and relative commutant corners}\label{sec:corners}

We first describe the finite set on which the maps will be tested. The same tests work in every nonzero corner cut out by the relative commutant. A compact map fixing the tests in the limit can still move the corner projection. We will recover the missing trace by allowing finitely many returns to the corner.

\subsection{Coefficients and the spectral gap}

Write~$L_x,R_x$ for left and right multiplication on~$L^2N=L^2(N,\tau)$. Inner products are linear in the first variable. A correspondence over~$N$ is a Hilbert space with commuting normal unital left and right actions of~$N$. A vector~$\xi$ is bounded if~$x\mapsto x\xi$ and~$x\mapsto \xi x$ extend to bounded maps on~$L^2N$. We call their norms the left and right bounds. The coefficient map~$T_\xi$ is determined by
\begin{equation*}
 \tau(T_\xi(x)y)=\ip{x\xi y}{\xi}\,.
\end{equation*}
Indeed, for~$V_\xi y=\xi y$, the operator~$V_\xi^*xV_\xi$ commutes with right multiplication and equals~$L_{T_\xi(x)}$. Thus~$T_\xi$ is normal and completely positive. Its left and right marginal densities are~$T_\xi^*(1)$ and~$T_\xi(1)$, respectively, where the adjoint is taken with respect to the trace. Their operator norms are the squares of the corresponding bounds.

Conversely, for a normal completely positive map~$T$ with bounded marginal densities, complete~$N\odot N$ modulo null vectors for the inner product
\begin{equation*}
 \ip{x\otimes y}{a\otimes b}=\tau(b^*T(a^*x)y)\,.
\end{equation*}
The outer actions give a correspondence, with~$\xi_T=1\otimes1$ of coefficient~$T$. Complete positivity gives positivity of this form and boundedness of the left action. Normality follows on elementary tensors from normality of~$T$ and~$\tau$. For bounded vectors~$\rho,\sigma$ we use the rules
\begin{equation}\label{coeff}
 T_{a\rho b}(x)=b^*T_\rho(a^*xa)b\,,\qquad T_{\rho\otimes_N\sigma}=T_\sigma\circ T_\rho\,.
\end{equation}
The second identity follows from the relative tensor product formula~$\ip{x(\rho\otimes_N\sigma)y}{\rho\otimes_N\sigma}=\ip{T_\rho(x)\sigma y}{\sigma}$. In particular,
\begin{equation}\label{fusion}
 \|\rho\otimes_N\sigma\|^2=\tau(T_\rho(1)T_\sigma^*(1))\,.
\end{equation}

First note that any tracial von Neumann algebra~$M$ with property~(T) has separable predual. Indeed, in the completely positive map formulation~\cite[Definition~14.2.1]{AP}, take a finite test set for each tolerance~$1/j$,~$j\ge1$. The trace-preserving expectation onto the algebra generated by their union fixes every test. It therefore moves each element of the unit ball by at most~$1/j$ in~$2$-norm for every~$j$. Thus the union generates~$M$, so~$L^2(M)$ is separable. This argument does not require factoriality.

For a factor~$M$ we use the correspondence formulation of property~(T) of Connes and Jones~\cite{CJ}. There is a symmetric probability measure~$\mu$ with finite support~$S\subset\U(M)$ and~$\mu(1)\ge1/2$ such that on every~$M$--$M$ correspondence~$\HH$,
\begin{equation}\label{gap}
 P\xi=\sum_{u\in S}\mu(u)u\xi u^*\,,\qquad
 0\le P\le I\,,\qquad \|P|_{(\HH^M)^\perp}\|\le q<1\,.
\end{equation}
Here~$\HH^M$ is the space of central vectors and~$q$ is independent of~$\HH$. For a~$\II$ factor, apply~\cite[Proposition~14.5.1(ii$''$) and Theorem~14.5.2]{AP} with tolerance~$1/2$. A unit vector perpendicular to~$\HH^M$ has distance one from that space, so at least one of the finitely many test commutators has norm bounded below uniformly. Write the tests as linear combinations of unitaries, include adjoints and give the identity half the mass. The lower bound on the resulting average of squared commutators gives the gap, and the identity term gives positivity. For a matrix factor one can average over the finite group generated by a cyclic shift and the diagonal matrix of consecutive roots of unity, then add the identity step. The group spans the matrix algebra.

The set~$S$ generates~$M$. In fact, let~$B=W^*(S)$ and take the pointed correspondence of the trace-preserving expectation~$E_B$. Its vector~$\xi$ satisfies
\begin{equation*}
 \|x\xi-\xi x\|^2=2\|x-E_B(x)\|_2^2\qquad(x\in M)\,.
\end{equation*}
Thus~$P\xi=\xi$. By~\eqref{gap},~$\xi$ is~$M$-central, so~$B=M$.

Choose unitary representatives of the tests, using a symmetric list with repetitions so that adjoint entries have adjoint lifts and the identity lifts to~$1$. Unitaries in a tracial ultraproduct lift to unitaries by polar decomposition and completion of the partial isometries in the finite factors. We suppress the coordinate index when working in a single factor. Write~$P$ for the corresponding average on a coordinate correspondence and~$A$ for the average of conjugations on~$L^2N$. Both are positive contractions. We assume a spectral gap only for the action of~$M$. Put
\begin{equation}\label{energy}
 \dd(\xi)=\ip{(I-P)\xi}{\xi}=\tfrac12\sum_u\mu(u)\|[u,\xi]\|^2\,,\qquad
 \dd(T)=\dd(\xi_T)\,,
\end{equation}
where~$[u,\xi]=u\xi-\xi u$. In particular~$\dd(T)=\tau(T(1))-\sum_u\mu(u)\Re\tau(T(u)u^*)$.

Call a normal completely positive map~$T$ \emph{admissible} if~$T(1)\le1$ and its~$L^2$ implementation is compact, self-adjoint and positive as a Hilbert space operator. We denote the implementation by the same letter. Both marginals equal~$h=T(1)$, and Schwarz's inequality and subtraciality give~$0\le T\le I$ on~$L^2N$. We will use
\begin{align}
 \|[u,h]\|_2&\le2\|[u,\xi_T]\|\,,\qquad
 \|[u,h]\|_1\le2\sqrt{\tau(h)}\,\|[u,\xi_T]\|\,,\label{marg}\\
 \|[u,T(x)]\|_2&\le\|[u,x]\|_2+2\|x\|_\infty\|[u,\xi_T]\|\,.\label{commmap}
\end{align}
Indeed, the coefficient of~$\eta=u\xi_Tu^*$ at~$x$ is~$uT(u^*xu)u^*$. Subtract the coefficient of~$\xi_T$ and pair with~$y$. The two terms after expansion are bounded in sum by~$\|x\|_\infty\|\eta-\xi_T\|(\|\eta y^*\|+\|\xi_T y\|)$. Both right bounds are at most one. Taking~$\|y\|_2\le1$ and using contractivity of~$T$ gives~\eqref{commmap}. Taking~$x=1$ and testing also on~$\|y\|_\infty\le1$ gives~\eqref{marg}.

\subsection{A finite return to a corner}

Suppose that condition~{\rm (i)} of Theorem~\ref{criterion} holds. Let~$D=M'\cap\Om$. For a nonzero projection~$p\in D$ choose nonzero projection lifts~$p_n$, changing them off an~$\omega$-large set if needed. Since~$\tau_n(p_n)\to_\omega\tau(p)>0$, the algebra~$p\Om p$ is the tracial ultraproduct of~$p_nN_np_n$ with normalized traces~$\tau_{p_n}$. The map~$x\mapsto xp$ identifies~$M$ with~$Mp$ and preserves the normalized trace, since~$M$ is a factor. We use the tests~$up$ and their unitary lifts in these corners. Throughout,~$o(1)$ denotes convergence to zero along~$\omega$.

\begin{lemma}\label{return}
For every such~$p$ there are admissible maps~$G_n$ on~$p_nN_np_n$ satisfying
\begin{equation*}
 \lim_\omega\tau_{p_n}(G_n(p_n))>99/100\,,\qquad \dd(G_n)=o(1)\,.
\end{equation*}
\end{lemma}
\begin{proof}
The tracial adjoint of a Markov map is again Markov, by duality for the trace pairing at each matrix level. Put~$T_n=\Phi_n^*\Phi_n$. These are admissible Markov maps. For any lifted test~$u_n$,
\begin{equation*}
 \|T_n(u_n)-u_n\|_2^2\le 1-\|\Phi_n(u_n)\|_2^2=o(1)
\end{equation*}
by~$T_n^2\le T_n$. Thus the induced Markov map~$T^\omega$ fixes every test unitary. Equality in the Schwarz inequality for these unitaries and their adjoints puts them in its multiplicative domain.

Work at one coordinate, writing~$p$ for~$p_n$ and~$r=1-p$. Let~$C_v(x)=vxv^*$, put~$T_{ab}=C_a T C_b$ for~$a,b\in\{p,r\}$ and set~$A_r=T_{rr}$. For an integer~$K\ge1$ take on~$pNp$
\begin{equation}\label{returns}
 G=T_{pp}+T_{pr}\Big(\sum_{j=0}^{K-1} A_r^j\Big)T_{rp}\,.
\end{equation}
The extra terms allow a passage through~$rNr$ before returning to~$pNp$. Each term is completely positive and compact on~$L^2$. For the ambient trace,~$T_{pr}=T_{rp}^*$ and~$0\le A_r\le I$, so~$G$ is positive self-adjoint on~$L^2(pNp)$, also after trace normalization.

Since~$T_{rp}(p)=r-A_r(r)$ and~$T_{pp}(p)=p-T_{pr}(r)$, the sum telescopes to give~$p-G(p)=T_{pr} A_r^K(r)\ge0$. The trace of the deficit satisfies
\begin{equation*}
 \tau(p-G(p))=\ip{A_r^K(r)}{(I-A_r)r}\le\frac{\tau(r)}{K+1}
\end{equation*}
by the scalar bound~$x^K(1-x)\le1/(K+1)$ on~$[0,1]$. Fix~$K$ so that~$(1-\tau(p))/((K+1)\tau(p))<1/100$ for the original ultraproduct projection. This gives the trace assertion.

With~$K$ fixed, formula~\eqref{returns} passes to the ultraproduct. Each compression there commutes with left multiplication by~$u\in S$, as does~$T^\omega$. Hence~$G^\omega(up)=uG^\omega(p)$, which gives zero limiting energy by~\eqref{energy}. This argument also covers~$p=1$.
\end{proof}

\section{Selection and averaging}\label{sec:select}

We now work in any one of the corners of Lemma~\ref{return}, including the whole algebra, and again write~$M,\Om,N,\tau$ for the corresponding objects with normalized traces. The only input about compact approximation from here through Section~\ref{sec:local} is the conclusion of that lemma. All coordinate constructions may be made on an~$\omega$-large set, with empty lists elsewhere.

\subsection{Selection with an overlap term}

An admissible map gives a bounded vector in its own correspondence. We also need a vector in the coarse correspondence, where a finite-rank operator can serve as a vector. To relate the two, fix
\begin{equation*}
 s=\tfrac14\,,\qquad \gamma=\tfrac1{100}\,,\qquad
 \beta=\frac{20}{1-q^2}\,,\qquad \eps=10^{-5}\,,\qquad t=\eps^3\,.
\end{equation*}
The choice of~$t$ compensates for the two applications of a compact map in Section~\ref{sec:local}. Given an admissible~$T$ and~$K\in N_+$, set~$h=T(1)$ and define
\begin{align*}
 Q_T&=(T-tI)_+\,,\qquad J(T)=\tr(Q_T^2)\,,\\
 \rr_K(T)&=\tau(h^2)-s\tau(h)-\gamma\tau(Kh)-\beta\dd(T)\,.
\end{align*}
Here~$\tr$ is the usual unnormalized trace on~$B(L^2N)$. The operator~$Q_T$ has finite rank and
\begin{equation}\label{distance}
 J(T)=\inf_{\|B\|\le t}\|T-B\|_{\HS}^2\,,
\end{equation}
with value~$+\infty$ allowed inside the infimum. Testing on orthonormal eigenvectors above~$t$ gives the lower bound, attained by~$B=T-Q_T$.

We maximize the ratio of~$\rr_K$ to~$J$ repeatedly, taking~$K$ to be the sum of the previous marginals. A large positive numerator favors a marginal with appreciable spectrum above~$s$ and small energy. The term~$\tau(Kh)$ discourages repeated use of the same part of the algebra.

\begin{lemma}\label{greedy}
At each coordinate in an~$\omega$-large set there is a finite list of admissible maps~$T_i$ and weights~$\alpha_i>0$ with the following properties. Write~$h_i=T_i(1)$,~$H_i=\sum_{j\le i}h_j$,~$H_0=0$,~$H=\sum_i h_i$,~$m=\tau(H)$ and~$\delta_n=1/(n+1)$. Then
\begin{align}
 &1\le m\le2\,,\qquad \tau(H^2)\le (1+2/\gamma)m\,,\label{size}\\
 &0<(1-\delta_n)\alpha_i J(T_i)\le\rr_{H_{i-1}}(T_i)\le\alpha_iJ(T_i)\,,\label{nearly}\\
 &\rr_{H_{i-1}}(R)\le\alpha_i J(R)\qquad\text{for every admissible~$R$}\,.\label{dual}
\end{align}
In particular~$W_n=\sum_i\alpha_i J(T_i)$ is bounded, and for any admissible competitors~$R_i$,
\begin{equation}\label{compare}
 \sum_i\alpha_i\big(J(T_i)-J(R_i)\big)
 \le\sum_i\big(\rr_{H_{i-1}}(T_i)-\rr_{H_{i-1}}(R_i)\big)+\delta_nW_n\,.
\end{equation}
\end{lemma}
\begin{proof}
While~$\tau(H_{i-1})<1$, let~$\alpha_i$ be the supremum of~$\rr_{H_{i-1}}(T)/J(T)$ over maps with positive numerator. The single map~$G=G_n$ from Lemma~\ref{return} satisfies~$\tau(G(1))>0.99$ and~$\beta\dd(G)<1/4$ on an~$\omega$-large set. Throughout the selection its numerator exceeds~$0.99^2-s-\gamma-1/4>0.4$.

Positivity on~$L^2$ gives~$\tau(h^2)=\ip{T^2 1}{1}\le\|T\|_{2\to2}\tau(h)$. A positive numerator therefore forces~$\|T\|_{2\to2}>s$, so that~$J(T)\ge(s-t)^2$. Since~$\rr_{H_{i-1}}(T)\le\tau(h)\le1$, the supremum is finite. It is at least~$0.4/J(G)$ independently of the step. Choose~$T_i$ within the factor~$1-\delta_n$ of this supremum. Its mass~$\tau(h_i)$ is at least~$0.4(1-\delta_n)(s-t)^2/J(G)>0$, which guarantees termination at this coordinate. Each increment has trace at most one.

To bound the sum of the marginals, use traciality to write
\begin{equation}\label{overlap}
 \sum_i\tau(H_{i-1}h_i)=\tfrac12\Big(\tau(H^2)-\sum_i\tau(h_i^2)\Big)\,.
\end{equation}
The left side is at most~$m/\gamma$ by positivity in~\eqref{nearly}. This gives~\eqref{size}. Finally~$(1-\delta_n)W_n\le m$, and subtracting~\eqref{dual} from the corresponding upper estimate for~$\alpha_i J(T_i)$ gives~\eqref{compare}.
\end{proof}
The partial sums on the right of~\eqref{compare} always refer to the selected maps, even when every competitor changes. No bound on the length of the list is implicit in this comparison.

\subsection{The two effects of averaging}

We record how to pass to a normal correspondence. Suppose a norm-bounded sequence of vectors~$\zeta_n$ in coordinate correspondences satisfies, for all~$x\in N_n$,
\begin{equation}\label{normal}
 \|x\zeta_n\|^2+\|\zeta_n x\|^2
 \le C\|x\|_\infty\|x\|_2+\eta_n\|x\|_\infty^2\,,\qquad \eta_n=o(1)\,.
\end{equation}
Then~$\zeta=(\zeta_n)_\omega$ generates a normal~$\Om$--$\Om$ correspondence in the Hilbert space ultraproduct. Indeed, uniformly bounded~$2$-null sequences annihilate~$\zeta$ on both sides. They form a two-sided ideal, so they annihilate the closed span of all two-sided translates. This gives actions of~$\Om$. For a projection~$e\in\Om$, lifted to projections by spectral cutoff, the two vector functionals of~$\zeta$ take values at most~$C\sqrt{\tau(e)}$. More generally, if~$e$ decreases to zero, apply~\eqref{normal} to lifts of~$ea$ and~$be$ to see that~$\|ea\zeta b\|+\|a\zeta be\|\to0$ for fixed~$a,b\in\Om$. Here~$\|ea\|_2\le\sqrt{\tau(e)}\|a\|_\infty$ and likewise for~$be$. Density gives normality on the entire closed span.

\begin{proposition}\label{averaging}
For the lists of Lemma~\ref{greedy}, put~$\xi_i=\xi_{T_i}$ and~$Q_i=Q_{T_i}$. Then for each lifted test~$u$,
\begin{equation*}
 \sum_i\dd(T_i)=o(1)\,,\qquad
 \sum_i\alpha_i\|[L_u,Q_i]\|_{\HS}^2=o(1)\,.
\end{equation*}
\end{proposition}
\begin{proof}
Set~$\eta_i=P\xi_i$,~$T'_i=T_{\eta_i}$ and~$h'_i=T'_i(1)$. Averaging the vectors produces a two-sided average on coefficient maps. Indeed the cross term for~$v\xi_i v^*$ in the first slot and~$w\xi_i w^*$ in the second gives~$wT_i(w^*xv)v^*$. Relabeling the indices gives
\begin{equation}\label{twosides}
 T'_i=\sum_{v,w}\mu(v)\mu(w)U_{vw}T_iU_{vw}^*\,,\qquad U_{vw}=L_v R_{w^*}\,.
\end{equation}
Thus~$T'_i$ is compact and positive self-adjoint on~$L^2$. Convexity of the squared norm of~$\eta_i y$ gives~$h'_i\le Ah_i\le1$. Complete positivity follows from the vector formula, so~$T'_i$ is admissible.

Write~$d_i=\dd(T_i)$. The loss of norm in the average and the marginal estimate~\eqref{marg} give
\begin{equation*}
 \tau(Ah_i-h'_i)=\ip{(I-P^2)\xi_i}{\xi_i}\le2d_i\,,\qquad
 \ip{(I-A)h_i}{h_i}\le4d_i\,.
\end{equation*}
Consequently~$\tau(h_i^2)-\tau((h'_i)^2)\le8d_i+4d_i$. For the first term use~$I-A^2\le2(I-A)$, and for the second use~$\tau(a^2-b^2)=\tau((a-b)(a+b))\le2\tau(a-b)$ when~$0\le b\le a\le1$. To estimate the overlap, sum before taking an upper bound. Self-adjointness of~$A$ gives
\begin{align*}
 \sum_i\tau(H_{i-1}(h'_i-h_i))
 &\le \sum_i\tau(H_{i-1}(A-I)h_i)\\
 &=\tfrac12\sum_i\ip{(I-A)h_i}{h_i}-\tfrac12\ip{(I-A)H}{H}
 \le 2\sum_i d_i\,.
\end{align*}

We now use the gap. The vector~$\bigoplus_i\xi_i$ has both marginals equal to~$H$, so~\eqref{normal} follows from~\eqref{size} and~$\tau(Hx^*x)\le\|H\|_2\|x\|_\infty\|x\|_2$, with the same bound for~$xx^*$. Write~$\Xi=(\bigoplus_i\xi_i)_\omega$. In the resulting normal correspondence the finite average~$P$ sends~$\Xi$ to~$(\bigoplus_i\eta_i)_\omega$. Hence
\begin{equation*}
 \lim_\omega\sum_i d_i=\ip{(I-P)\Xi}{\Xi}\,,\qquad
 \lim_\omega\sum_i\dd(T'_i)=\ip{(I-P)P\Xi}{P\Xi}\,.
\end{equation*}
The vector~$(I-P)^{1/2}\Xi$ is orthogonal to~$\HH^M$. Applying~\eqref{gap} to this vector and commuting~$P$ with~$(I-P)^{1/2}$ gives
\begin{equation}\label{gapgain}
 \sum_i\dd(T'_i)\le q^2\sum_i d_i+o(1)\,.
\end{equation}
The estimate uses the total energy, even when individual summands have arbitrarily small norm.

Finally, averaging~$T_i-Q_i$ as in~\eqref{twosides} preserves the norm bound~$t$. By~\eqref{distance},
\begin{equation*}
 J(T'_i)\le\Big\|\sum_{v,w}\mu(v)\mu(w)U_{vw}Q_iU_{vw}^*\Big\|_{\HS}^2\,.
\end{equation*}
Subtracting the right side from~$J(T_i)$ gives the variance of the family in this average. It equals half the weighted sum of the squared pairwise distances. The pair~$(1,1),(u,1)$ and its reverse contribute~$c_u\|[L_u,Q_i]\|_{\HS}^2$ for a fixed~$c_u>0$ when~$u\ne1$. Insert~$T'_i$ in~\eqref{compare}. Using~\eqref{gapgain} and~$\tau(h'_i)\le\tau(h_i)$, we obtain
\begin{equation*}
 0\le\sum_i\alpha_i\big(J(T_i)-J(T'_i)\big)
 \le\big(12+2\gamma-\beta(1-q^2)\big)\sum_i d_i+o(1)\,.
\end{equation*}
The coefficient is negative. Both the energy sum and the weighted variance therefore tend to zero.
\end{proof}

\subsection{Control on small projections}

Identify the coarse correspondence~$L^2N\otimes L^2N$ with the Hilbert--Schmidt operators on~$L^2N$ by sending~$a\otimes b$ to the map~$z\mapsto\ip{z}{b^*}a$. Its bimodule actions are~$x\cdot Q\cdot y=L_xQL_y$. In the direct sum of copies of this space form
\begin{equation}\label{theta}
 \theta_n=\bigoplus_i\sqrt{\alpha_i}\,Q_i\,,\qquad \|\theta_n\|^2=W_n\,.
\end{equation}
Proposition~\ref{averaging} gives asymptotic commutation with the tests. For centrality in the ultraproduct we must still prove normality, and for a nonzero vector we must bound~$W_n$ from below. We address normality first.

\begin{proposition}\label{domination}
For every coordinate projection~$p$, one has
\begin{equation}\label{projection}
 \|p\theta_n\|^2=\|\theta_n p\|^2
 \le(4+\gamma+4\beta)\tau(pH)+\delta_nW_n+\beta\sum_i\dd(T_i)\,.
\end{equation}
Consequently~$(\theta_n)_\omega$ generates a normal correspondence and is~$M$-central.
\end{proposition}
\begin{proof}
Compress every map by the same projection~$v=1-p$. With~$\Pi=C_v$, the admissible competitors~$S_i=\Pi T_i\Pi$ have vectors~$\rho_i=v\xi_i v$ and marginals~$l_i=vT_i(v)v\le vh_iv$. The projections onto the left and right~$v$-spaces commute, so
\begin{equation*}
 \sum_i\|\xi_i-\rho_i\|^2\le\sum_i\big(\|p\xi_i\|^2+\|\xi_i p\|^2\big)=2\tau(pH)\,.
\end{equation*}
Applying~$(I-P)^{1/2}$ and using~$(a+b)^2\le2a^2+2b^2$ bounds~$\sum_i(\dd(S_i)-\dd(T_i))$ by~$\sum_i\dd(T_i)+4\tau(pH)$.

For the terms involving the marginal, first note that~$\tau(l_i)\le\tau(h_i)$. Expansion gives~$\tau(h_i^2)-\tau(h_i v h_i v)\le2\tau(ph_i^2)$. Also~$vh_iv-l_i=vT_i(p)v$ has trace at most~$\tau(ph_i)$ by self-adjointness. Hence~$\tau(h_i^2)-\tau(l_i^2)\le4\tau(ph_i)$. For the overlap use the symmetry of~$(a,b)\mapsto\tau(avbv)$ to sum the cross terms and obtain
\begin{align*}
 \sum_i\tau(H_{i-1}(l_i-h_i))
 &\le\tfrac12\big(\tau(HvHv)-\tau(H^2)\big)
 +\tfrac12\sum_i\big(\tau(h_i^2)-\tau(h_i v h_i v)\big)\\
 &\le\tau(pH)\,,
\end{align*}
where~$\|vHv\|_2\le\|H\|_2$.

Since~$\|\Pi(T_i-Q_i)\Pi\|\le t$ and~$L_p\Pi=0$, we have
\begin{equation*}
 J(S_i)\le\|\Pi Q_i\Pi\|_{\HS}^2\le J(T_i)-\|L_p Q_i\|_{\HS}^2\,.
\end{equation*}
Comparison~\eqref{compare} now gives~\eqref{projection}, with equality of the two norms by self-adjointness of~$Q_i$.

Integrate~\eqref{projection} over the spectral projections of~$x^*x$ for the left action and of~$xx^*$ for the right action. Each additive error is multiplied by at most~$\|x\|_\infty^2$. Thus~\eqref{size} and Proposition~\ref{averaging} give~\eqref{normal}. The limiting vector is fixed by~$P$ by Proposition~\ref{averaging}, so~\eqref{gap} gives centrality.
\end{proof}

\section{A weighted estimate for partial sums}\label{sec:log}

To keep a large value of~$\rr_{H_{i-1}}$ after normalizing a map, we will cut it down where~$H_{i-1}$ is small. This introduces one commutator for each partial sum. The relevant error is measured against the next increment~$h_i$. A discrete estimate for two increasing sequences of positive operators controls all these errors at once.

\begin{lemma}\label{log}
Let~$0\le h_i\le1$ be a finite list in a finite tracial von Neumann algebra, let~$H_i=\sum_{j\le i}h_j$ with~$H_0=0$, and let~$u$ be unitary. For every~$a>0$,
\begin{equation}\label{resolvent}
 \sum_i\|[u,(a1+H_{i-1})^{-1}]\sqrt{h_i}\|_2^2
 \le\frac{2(a+1)}{a^3}\sum_i\|[u,h_i]\|_1\,.
\end{equation}
Consequently, along any sequence of such lists with~$\sum_i\tau(h_i)=O(1)$ and~$\sum_i\|[u,h_i]\|_1=o(1)$, every continuous~$F$ on~$[0,\infty)$ with a finite limit at infinity satisfies
\begin{equation}\label{continuous}
 \sum_i\|[u,F(H_{i-1})]\sqrt{h_i}\|_2^2=o(1)\,.
\end{equation}
\end{lemma}
\begin{proof}
At step~$i$ put~$X=a1+H_{i-1}$,~$Y=uXu^*$,~$h=h_i$,~$k=uhu^*$. Write~$X'=X+h$,~$Y'=Y+k$,~$D=X-Y$,~$d=h-k$ and~$\Delta=X^{-1}-Y^{-1}$. The quantity to be summed on the left of~\eqref{resolvent} is~$\|\Delta\sqrt k\|_2^2$, since~$\sqrt k=u\sqrt h\,u^*$.

Measure the discrepancy by
\begin{equation*}
 E=\tau(X^{-1}D Y^{-1}D)=\|X^{-1/2}D Y^{-1/2}\|_2^2\,.
\end{equation*}
Let~$E'$ be its value at~$(X',Y')$ and insert the intermediate value~$E_*=\tau(X'^{-1}D Y'^{-1}D)$. Changing the difference from~$D$ to~$D'=D+d$ has a cost controlled by~$\|d\|_1$. Indeed, expand~$D=D'-d$ in~$E_*$ and use~$X'^{-1}D'Y'^{-1}=Y'^{-1}-X'^{-1}$ to get
\begin{equation*}
 E'-E_*=2\tau\big(d(Y'^{-1}-X'^{-1})\big)-\tau(X'^{-1}dY'^{-1}d)
 \le 2a^{-1}\|d\|_1\,.
\end{equation*}
Here both inverses lie between zero and~$a^{-1}1$.

Changing just the inverses decreases the discrepancy. In fact, the term
$\tau((X^{-1}-X'^{-1})D Y'^{-1}D)$ is nonnegative as the trace of a product of two positive operators. Dropping it gives
\begin{equation*}
 E-E_*\ge\tau\big(X^{-1}D(Y^{-1}-Y'^{-1})D\big)\,.
\end{equation*}
The resolvent identity gives
\begin{align*}
 Y^{-1}-Y'^{-1}
 &=Y^{-1}\sqrt k\,(1+\sqrt k\,Y^{-1}\sqrt k)^{-1}\sqrt k\,Y^{-1}\\
 &\ge\frac{a}{a+1}Y^{-1}kY^{-1}\,.
\end{align*}
Using~$Y^{-1}DX^{-1}=X^{-1}DY^{-1}=-\Delta$ and cyclicity of the trace, we conclude
\begin{equation*}
 E-E_*\ge\frac{a}{a+1}\tau(k\Delta X\Delta)
 \ge\frac{a^2}{a+1}\|\Delta\sqrt k\|_2^2\,.
\end{equation*}
Sum the two bounds over the list. The initial value of~$E$ is zero and its final value is nonnegative. This proves~\eqref{resolvent}.

The uniform closure of the span of the constants and the functions~$(a+x)^{-1}$,~$a>0$, is an algebra by partial fractions and continuity in~$a$. It separates points on~$[0,\infty]$. The Stone--Weierstrass theorem now gives~\eqref{continuous}, since replacing~$F$ by~$G$ changes the square root of the left side by at most~$2\|F-G\|_\infty(\sum_i\tau(h_i))^{1/2}$.
\end{proof}

\section{Localization and spectral mass}\label{sec:local}

Near maximality in Lemma~\ref{greedy} gives no uniform lower bound on~$W_n$, since even the initial competitor~$G_n$ may have arbitrarily large~$J(G_n)$. To use~\eqref{dual}, we need competitors with large total numerator and spectral costs controlled by those of the selected maps. We first compress where the overlap term is small, keeping the sum of the support traces bounded. This makes the errors of normalization summable.

\subsection{Compression before normalization}

\begin{lemma}\label{compress}
There are contractions~$V_i\in N$ such that~$B_i=C_{V_i^*}T_i C_{V_i}$ are admissible and, writing~$k_i=B_i(1)$ and~$e_i=\supp k_i$, we have
\begin{align}
 e_i&\le\one_{[0,1/2]}(\gamma H_{i-1})\,,\qquad \sum_i\dd(B_i)=o(1)\,,\label{location}\\
 \sum_i\tau(k_i)&\ge(3/25)^2m\,,\qquad \sum_i\tau(e_i)\le16m\,.\label{kbounds}
\end{align}
\end{lemma}
\begin{proof}
Let~$F$ equal one on~$[0,7/16]$ and zero on~$[1/2,\infty)$, with linear interpolation. Let~$y$ equal zero on~$[0,1/16]$ and one on~$[1/8,1]$, again with linear interpolation. Put
\begin{equation*}
 F_i=F(\gamma H_{i-1})\,,\qquad Y_i=y(h_i)\,,\qquad V_i=Y_iF_i\,,\qquad p_i=V_i^*h_i V_i\,.
\end{equation*}
The order of the two cutoffs places the support of the positive contraction~$p_i$ under the required spectral projection. We first estimate how much trace survives both cutoffs.

Set~$L=\sum_i\tau(F_i^2 h_i)$ and~$b=7/(16\gamma)$. Then
\begin{equation}\label{L}
 L\ge\tau(\min(H,b1))\,.
\end{equation}
Indeed, for~$K\ge0$ the trace of~$\min(K,b1)$ is the infimum of~$\tau(eK)+b\tau(1-e)$ over projections~$e$, attained at~$\one_{[0,b]}(K)$. This follows by separating the positive and negative parts of~$K-b1$. Evaluate the increment from~$H_{i-1}$ to~$H_i$ at the minimizer for~$H_{i-1}$. This projection is dominated by~$F_i^2$, so the increment is at most~$\tau(F_i^2 h_i)$. Summation proves~\eqref{L}.

Write~$U=\sum_i\tau(h_i^2)$. Using~$h_i^2\le h_i$ against~$1-F_i^2$ and~$h_i^2\le h_i/8+Y_i h_iY_i$ against~$F_i^2$ gives
\begin{equation*}
 U\le m-\tfrac78 L+\sum_i\tau(p_i)\,.
\end{equation*}
On the other hand, summing~\eqref{nearly} and using~\eqref{overlap} gives~$U\ge sm+\tfrac\gamma2(\tau(H^2)-U)$. Since~$U\le m$, we get
\begin{equation*}
 \sum_i\tau(p_i)\ge(s-\gamma/2-1)m+\tfrac78 L+\tfrac\gamma2\tau(H^2)\,.
\end{equation*}
For~$x>0$,
\begin{equation*}
 \tfrac78\min\{1,7/(16x)\}+x/2\ge\tfrac78
\end{equation*}
by the arithmetic--geometric mean inequality when~$x>7/16$. Apply this to~$x=\gamma H$ with weight~$H$, interpreting the weighted function as zero at the origin. By~\eqref{L} we obtain
\begin{equation}\label{pbig}
 \sum_i\tau(p_i)\ge(s-\gamma/2-1/8)m=\tfrac3{25}m\,.
\end{equation}

Now~$C_{V_i}^*=C_{V_i^*}$ on~$L^2$, and~$0\le k_i\le p_i$. Thus~$B_i$ is admissible and has the asserted support restriction. Since~$e_i\le\supp(V_i^*V_i)$, the polar decomposition of~$V_i$ gives~$\tau(e_i)\le\tau(\supp(V_iV_i^*))\le\tau(\one_{(1/16,1]}(h_i))\le16\tau(h_i)$. To see how much mass survives compression at both ends, put~$f_i=V_iV_i^*$. Positivity of~$T_i$ on~$L^2$ gives
\begin{equation*}
 \tau(k_i)=\ip{T_i f_i}{f_i}
 \ge\frac{|\ip{T_i1}{f_i}|^2}{\ip{T_i1}{1}}
 =\frac{\tau(p_i)^2}{\tau(h_i)}\,.
\end{equation*}
Cauchy--Schwarz and~\eqref{pbig} give~\eqref{kbounds}.

It remains to control the energy. By~\eqref{marg}, Proposition~\ref{averaging} and Cauchy--Schwarz,
\begin{equation*}
 \sum_i\|[u,h_i]\|_1=o(1)\,,\qquad \sum_i\|[u,h_i]\|_2^2=o(1)
\end{equation*}
for each test~$u$. For self-adjoint~$x$ and a Lipschitz function~$g$ on its spectrum,
\begin{equation}\label{lip}
 \|[u,g(x)]\|_2\le\mathrm{Lip}(g)\|[u,x]\|_2
\end{equation}
by the joint spectral calculus of~$L_x$ and~$R_x$ applied to~$u$. Hence~$\sum_i\|[u,Y_i]\|_2^2=o(1)$, while Lemma~\ref{log} gives~$\sum_i\|[u,F_i]\sqrt{h_i}\|_2^2=o(1)$.

The vector~$\zeta_i=V_i^*\xi_i V_i$ has coefficient~$B_i$. As~$Y_i$ commutes with~$h_i$,
\begin{equation*}
 \|[u,V_i^*]\xi_i\|=\|[u,F_iY_i]\sqrt{h_i}\|_2
 \le\|[u,F_i]\sqrt{h_i}\|_2+\|[u,Y_i]\|_2\,.
\end{equation*}
For~$\|\xi_i[u,V_i]\|$ the same estimate holds with~$u^*$ in place of~$u$, by taking the adjoint inside the marginal norm. Expanding~$[u,\zeta_i]$ by the product rule and summing squares yields~\eqref{location}.
\end{proof}

\subsection{Normalization at bounded spectral cost}

\begin{proposition}\label{mass}
The vectors in~\eqref{theta} satisfy
\begin{equation*}
 \lim_\omega W_n\ge\frac{3\eps^3}{4000}>0\,.
\end{equation*}
\end{proposition}
\begin{proof}
For the maps~$B_i$ of Lemma~\ref{compress}, we normalize the outer marginals of two copies of~$B_i$ and insert a second normalization between them. The second copy makes the bound on the new singular values quadratic in the original ones.

\emph{Choice of a spectral interval.}
Divide~$[\eps,2\eps]$ into~$\eps^{-1}$ intervals of equal length. By~\eqref{kbounds} some interval with endpoints~$l<r$ satisfies
\begin{equation*}
 \sum_i\tau(\one_{(l,r)}(k_i))\le16\eps m\,.
\end{equation*}
Let~$\chi$ be zero up to~$l$, linear between~$l$ and~$r$ and one from~$r$ onwards. Set~$g(x)=\chi(x)x^{-1/2}$ for~$x>0$ and~$g(0)=0$. Define
\begin{align*}
 a_i&=g(k_i)\,,\qquad z_i=B_i(a_i^2)\,,\qquad b_i=(z_i+\eps1)^{-1/2}\,,\\
 R_i&=C_{a_i} B_i C_{b_i} B_i C_{a_i}\,,\qquad w_i=R_i(1)\,,\qquad r_i=a_i k_i a_i=\chi(k_i)^2\,.
\end{align*}
The multipliers have norm at most~$\eps^{-1/2}$. On~$L^2$ we have
\begin{equation}\label{square}
 R_i=D_i^*D_i\,,\qquad D_i=C_{\sqrt{b_i}}B_i C_{a_i}\,.
\end{equation}
Since~$b_i z_i b_i\le1$, we have~$0\le w_i\le r_i\le e_i$. Thus~$R_i$ is admissible.

\emph{Trace retained.}
Self-adjointness of~$B_i$ gives
\begin{equation*}
 \tau(r_i-w_i)=\tau\big(z_i(1-b_i z_i b_i)\big)
 =\eps\tau\big(z_i(z_i+\eps1)^{-1}\big)\le\eps\tau(e_i)\,,
\end{equation*}
since~$z_i\le\|a_i\|_\infty^2 k_i$. Also~$r_i\ge k_i-2\eps e_i$, and~$r_i-r_i^2$ vanishes off the open transition interval in the spectrum of~$k_i$. Hence
\begin{equation*}
 \sum_i\tau(r_i)\ge\big((3/25)^2-32\eps\big)m\,,\qquad
 \sum_i\tau(r_i-r_i^2)\le16\eps m\,.
\end{equation*}
By~\eqref{location},~$\gamma e_i H_{i-1} e_i\le e_i/2$. As~$w_i=e_i w_i e_i$, this gives~$\gamma\tau(H_{i-1}w_i)\le\tfrac12\tau(w_i)$. Using~$\tau(r_i^2-w_i^2)\le2\tau(r_i-w_i)$, we conclude
\begin{align}
 &\sum_i\big(\tau(w_i^2)-s\tau(w_i)-\gamma\tau(H_{i-1}w_i)\big)\nonumber\\
 &\quad\ge\sum_i\big(\tfrac14\tau(r_i)-\tau(r_i-r_i^2)-2\tau(r_i-w_i)\big)\nonumber\\
 &\quad\ge(9/2500-56\eps)m\ge 3m/1000\,.\label{large}
\end{align}

\emph{Energy.}
As the interval varies,~$g$ ranges over a fixed finite set of Lipschitz functions. By~\eqref{marg}, \eqref{location} and~\eqref{lip},~$\sum_i\|[u,a_i]\|_2^2=o(1)$. Apply~\eqref{commmap} to~$B_i$ at~$a_i^2$ and then~\eqref{lip} to~$x\mapsto(x+\eps)^{-1/2}$ on~$[0,\infty)$ to obtain
\begin{equation*}
 \sum_i\big(\|[u,z_i]\|_2^2+\|[u,b_i]\|_2^2\big)=o(1)\,.
\end{equation*}
In two copies of the correspondence containing~$\zeta_i$ put~$\rho_i=a_i\zeta_i b_i$ and~$\sigma_i=\zeta_i a_i$. By~\eqref{coeff},~$T_{\rho_i}=C_{b_i}B_i C_{a_i}$ and~$T_{\sigma_i}=C_{a_i} B_i$, so~$\rho_i\otimes_N\sigma_i$ has coefficient~$R_i$. The balancing relation gives
\begin{equation*}
 [u,\rho_i\otimes_N\sigma_i]=[u,\rho_i]\otimes_N\sigma_i+\rho_i\otimes_N[u,\sigma_i]\,.
\end{equation*}
Here~$T_{\rho_i}(1)=b_i z_i b_i\le1$ and~$T_{\sigma_i}^*(1)=z_i\le\eps^{-1}k_i\le\eps^{-1}1$. Thus~\eqref{fusion} bounds the norm on the left by
$\eps^{-1/2}\|[u,\rho_i]\|+\|[u,\sigma_i]\|$.
Both bounds of~$\zeta_i$ are at most one. Expanding the two commutators by the product rule and using~\eqref{location} therefore gives~$\sum_i\dd(R_i)=o(1)$.

\emph{Spectral cost.}
Write~$\sigma_j(X)$ for the singular values of a compact operator in decreasing order. Since~$\|C_v\|_{2\to2}\le\|v\|_\infty^2$ and~$V_i$ is contractive, the ideal inequality for singular values gives
\begin{equation*}
 \sigma_j(D_i)\le\|b_i\|_\infty\|a_i\|_\infty^2\,\sigma_j(T_i)\le\eps^{-3/2}\sigma_j(T_i)\,.
\end{equation*}
Indeed, multiply an approximation to~$T_i$ of rank below~$j$ by the same outer operators. By~\eqref{square} and contractivity,
\begin{equation*}
 \sigma_j(R_i)=\sigma_j(D_i)^2\le f(\sigma_j(T_i))\,,\qquad
 f(x)=\min\{1,\eps^{-3}x^2\}\quad(x\ge0)\,.
\end{equation*}
The function~$f$ is nondecreasing, has Lipschitz constant~$2\eps^{-3/2}$ and fixes~$t=\eps^3$. Consequently~$(f(x)-t)_+\le2\eps^{-3/2}(x-t)_+$ and~$J(R_i)\le4\eps^{-3}J(T_i)$. The positivity on~$L^2$ identifies the singular values with the eigenvalues in this last comparison. By~\eqref{dual} and~\eqref{large},
\begin{equation*}
 4\eps^{-3} W_n\ge\sum_i\alpha_i J(R_i)\ge\sum_i\rr_{H_{i-1}}(R_i)\ge3m/1000-o(1)\,.
\end{equation*}
Since~$m\ge1$, this proves the assertion.
\end{proof}

In particular, Propositions~\ref{domination} and~\ref{mass} give a nonzero central vector in a normal part of the Hilbert ultraproduct of amplified coarse correspondences. By Lemma~\ref{return} this conclusion holds in every nonzero relative commutant corner.

\section{From central vectors to matrix subfactors}\label{sec:assembly}

Return to the original inclusion~$M\subset\Om$. A single nonzero~$M$-central vector has a tracial vector functional on~$M$, but its right functional on~$\Om$ may be supported on a proper projection. We first arrange that this functional is the ambient trace. That equality will allow us to normalize a factorization at the coordinate level.

\subsection{Prescribing the right functional}

\begin{proposition}\label{coarse}
Assume~{\rm (i)} of Theorem~\ref{criterion}. In the Hilbert ultraproduct of countably amplified coarse correspondences of~$N_n$ there is a vector~$\eta$ generating a normal~$\Om$--$\Om$ correspondence such that
\begin{equation*}
 x\eta=\eta x\quad(x\in M)\,,\qquad \ip{\eta y}{\eta}=\tau(y)\quad(y\in\Om)\,.
\end{equation*}
\end{proposition}
\begin{proof}
Fix a nonzero projection~$p\in D=M'\cap\Om$. Apply the construction of Sections~\ref{sec:corners}--\ref{sec:local} to~$Mp\subset p\Om p$. Each copy of the coarse space of~$p_nN_np_n$ embeds isometrically into the ambient coarse space by
\begin{equation*}
 a\otimes b\longmapsto \tau_n(p_n)^{-1}a\otimes b\,.
\end{equation*}
Let~$\theta_n$ be the images of the corner vectors in~\eqref{theta}, and~$\theta=(\theta_n)_\omega$. They satisfy~$p_n\theta_n p_n=\theta_n$. To see normality for the ambient actions, use
\begin{equation*}
 \|x\theta_n\|=\|(p_n x^*x p_n)^{1/2}\theta_n\|\,,\qquad
 \|\theta_n x\|=\|\theta_n(p_n xx^* p_n)^{1/2}\|\,.
\end{equation*}
Both square roots have operator norm at most~$\|x\|_\infty$ and normalized corner~$2$-norm at most~$\tau_n(p_n)^{-1/2}\|x\|_2$. Thus~\eqref{normal} in the corner gives~\eqref{normal} in the ambient algebra on an~$\omega$-large set. The vector~$\theta$ is nonzero by Proposition~\ref{mass}, and for~$x\in M$ it satisfies~$x\theta=(xp)\theta=\theta(xp)=\theta x$.

Write~$\ip{\theta y}{\theta}=\tau(hy)$ with~$h\in L^1(\Om)_+$, nonzero and supported under~$p$. The functional is invariant under conjugation by~$\U(M)$ since~$\theta$ is~$M$-central. Thus the spectral projections of~$h$ belong to~$D$. For some~$0<a<b<\infty$ the projection~$e=\one_{[a,b]}(h)$ is nonzero. Multiplying~$\theta$ on the right by~$h^{-1/2}e$, taken to be zero off~$e$, gives an~$M$-central vector with right density~$e$. The multiplier is a bounded element of~$D$.

Choose a maximal orthogonal family of nonzero projections obtainable in this way. It is countable by faithfulness and finiteness of the trace, and it sums to~$1$ since we can repeat the construction in any nonzero complementary corner. Put the vectors in separate copies and take their direct sum~$\eta$. The squared norms sum to~$\tau(1)=1$, and the right densities sum to~$1$. Finite sums embed isometrically in the Hilbert ultraproduct of the coordinate direct sums, intertwining both actions. The isometry extends by completion and the countable copies can be absorbed in the amplification. In particular the cyclic actions on~$\eta$ remain normal.
\end{proof}

\subsection{Factorization through matrices}

\begin{proof}[Proof of Theorem~\ref{criterion}]
Under~{\rm (ii)}, take~$\Phi_n=E_{A_n}$. These conditional expectations have finite rank and fix every element of~$\prod_\omega A_n$ in the limit. We prove the converse by realizing the right functional of Proposition~\ref{coarse} with finite tensors.

Absorb the amplification into the first tensor factor and approximate a representative of~$\eta$ at coordinate~$n$ to within~$1/n$ by a finite sum of elementary tensors with second legs in~$N_n$. Orthonormalizing the first legs gives
\begin{equation*}
 \eta_n=\sum_{j=1}^{d_n}f_{nj}\otimes c_{nj}\,,\qquad
 f_{nj}\in L^2N_n\otimes\ell^2\ \text{orthonormal}\,,\quad c_{nj}\in N_n\,.
\end{equation*}
We may take~$d_n\ge1$. Put~$b_n=\sum_j c_{nj}^*c_{nj}$. Since the right functional of~$\eta$ is the trace on all of~$\Om$, we have~$\lim_\omega\tau_n((b_n-1)y_n)=0$ for every uniformly bounded sequence~$(y_n)$. Taking~$y_n=\operatorname{sgn}(b_n-1)$ gives~$\|b_n-1\|_1=o(1)$. Replace each~$c_{nj}$ by~$c_{nj}(1\vee b_n)^{-1/2}$, using spectral calculus. The squared change in~$\eta_n$ is~$\tau_n(((\sqrt{b_n}-1)_+)^2)\le\tau_n((b_n-1)_+)$. The new vectors therefore represent the same~$\eta$, and their new densities satisfy~$b_n\le1$ and~$\|1-b_n\|_2=o(1)$.

Suppress~$n$ and define maps from~$N$ to~$M_d(\C)$ and back by
\begin{equation*}
 \phi(x)_{ij}=\ip{(L_x\otimes1)f_j}{f_i}\,,\qquad
 \psi_0(B)=\sum_{i,j}c_i^* B_{ij}c_j\,.
\end{equation*}
The first is a unital completely positive compression. The second is completely positive with~$\psi_0(1)=b\le1$. The operator~$V\colon L^2N\to(L^2N\otimes\ell^2)\otimes L^2N$,~$Vy=\eta_n y$, is contractive since~$b\le1$. From~$V^*(x\eta_n)=\psi_0\phi(x)$ and~$V^*(\eta_n x)=b x$ we get
\begin{equation*}
 \|\psi_0\phi(x)-b x\|_2\le\|x\eta_n-\eta_n x\|\,.
\end{equation*}
Let~$\psi(B)=\psi_0(B)+\mathrm{tr}_d(B)(1-b)$ with~$\mathrm{tr}_d$ the normalized trace. Both maps are now unital and completely positive. For any lifted test~$u_n$,
\begin{equation}\label{matrixapprox}
 \|\psi_n\phi_n(u_n)-u_n\|_2
 \le\|u_n\eta_n-\eta_nu_n\|+2\|1-b_n\|_2=o(1)\,.
\end{equation}

We use Haagerup's approximation theorem~\cite{Haa} in the quantitative form of~\cite[Theorem~3.4]{Pet}. Given~$k$ and~$\lambda>0$, there is~$\delta>0$ independent of the~$\II$ factor such that if~$k$ unitaries are moved by less than~$\delta$ in~$2$-norm by a unital completely positive factorization through a matrix algebra, their~$2$-distances to a common finite-dimensional von Neumann subalgebra are less than~$\lambda$. No trace condition on the two maps is required. Thus, by~\eqref{matrixapprox},
\begin{equation*}
 \inf_{B\subset N_n\ {\rm finite\ dimensional}}\ \max_{u\in S}
 \|u_n-E_B(u_n)\|_2\longrightarrow_\omega0\,.
\end{equation*}
Choose a unital algebra~$B_n$ within~$1/n$ of this infimum.

We include the passage to full matrix algebras, cf.~\cite[Remark~3.6]{Pet}. Fix a coordinate and write~$B=\bigoplus_l M_{k_l}(\C)$ with matrix units~$e^l_{ij}$. For an integer~$d$ split off~$\lfloor d\tau(e^l_{11})\rfloor$ orthogonal subprojections of trace~$1/d$ from each~$e^l_{11}$. Transport them to the other diagonal entries by~$e^l_{i1}$, including the original projections for~$i=1$. Their sum~$z$ commutes with~$B$ and~$\tau(1-z)\le\sum_l k_l/d$. Split the remainder into projections of trace~$1/d$. These splittings are possible by diffuseness.

The resulting~$d$ equivalent projections are diagonal units of a unital matrix algebra~$A\simeq M_d(\C)$ with~$zB\subset A$. Indeed, take partial isometries from one common initial projection onto the pieces in~$e^l_{11}$ and onto the remainder pieces. For each transported piece take~$e^l_{i1}$ times the corresponding partial isometry. Pairwise products of these isometries with adjoints give matrix units whose sums include~$ze^l_{ij}$. Hence~$\dist_2(x,A)\le\|x-zx\|_2\le\sqrt{\tau(1-z)}$ on the unit ball of~$B$. Choose~$d$ large enough at coordinate~$n$ to make this bound less than~$1/n$.

Applying the estimate to~$E_{B_n}(u_n)$ gives~$\|u_n-E_{A_n}(u_n)\|_2=o(1)$ for each~$u\in S$. These conditional expectations give bounded lifts in~$A_n$. The von Neumann algebra~$\prod_\omega A_n$ thus contains~$S$ and hence~$M$.
\end{proof}

\section{Finite tests and diagonal embeddings}\label{sec:applications}

We give a formulation involving one tuple in one factor. It is uniform over the ambient factor and requires no bound on the ranks of the compact approximations. For a tuple~$v$ of unitaries we write~$w(v)$ for evaluation of a word in the entries and their adjoints.

\begin{corollary}\label{finite}
Let~$u=(u_1,\ldots,u_k)$ be any generating tuple of unitaries of a property~{\rm (T)} factor~$M$. For every~$\lambda>0$ there are~$L\in\mathbb N$ and~$\delta>0$ with the following property. Let~$v=(v_1,\ldots,v_k)$ be a unitary tuple in a~$\II$ factor~$N$ with
\begin{equation*}
 |\tau_N(w(v))-\tau_M(w(u))|<\delta\quad\text{for all words of length at most~$L$}\,.
\end{equation*}
If there is a compact Markov map~$\Phi$ on~$N$ such that~$\max_j\|\Phi(v_j)-v_j\|_2<\delta$, then some unital full matrix subalgebra~$A\subset N$ satisfies
\begin{equation*}
 \max_j\dist_2(v_j,A)<\lambda\,.
\end{equation*}
In particular the moment condition alone suffices when~$N$ has the Haagerup approximation property.
\end{corollary}
\begin{proof}
If this fails, choose counterexamples~$(N_n,v^{(n)},\Phi_n)$ for~$L=n$ and~$\delta=1/n$. The tuple~$v^\omega$ in~$\prod_\omega N_n$ has the same joint~$*$-moments as~$u$. Sending~$P(u)$ to~$P(v^\omega)$ for~$*$-polynomials~$P$ thus defines an isometry of the polynomial subspaces in~$L^2$. It extends to a unitary between the corresponding tracial GNS spaces and intertwines left multiplication by the generators. It therefore identifies~$M$ with~$W^*(v^\omega)$ by a trace-preserving isomorphism. The induced Markov map fixes the tuple and hence its generated algebra. Theorem~\ref{criterion} gives matrix subalgebras~$A_n$ with~$\max_j\dist_2(v_j^{(n)},A_n)\to_\omega0$, contradicting the choice of the tuples.
\end{proof}

\begin{corollary}\label{anyindex}
Theorem~\ref{criterion} and Corollary~\ref{main} hold for every ultrafilter~$\mathcal V$ on an arbitrary index set~$I$.
\end{corollary}
\begin{proof}
Conditional expectations still give the implication from~{\rm (ii)} to~{\rm (i)}. For the other direction, let~$M\subset\prod_{\mathcal V}N_i$ be a property~(T) subfactor. Lift a finite generating tuple~$u$ of unitaries to unitary tuples~$v_i=(v_{i1},\ldots,v_{ik})$. We consider two hypotheses, either that maps~$\Phi_i$ as in~{\rm (i)} are given or that every~$N_i$ has the Haagerup approximation property.

Suppose first that~$\mathcal V$ is countably incomplete. Put
\begin{equation*}
 d_i=\inf_{A\subset N_i}\max_{1\le j\le k}\dist_2(v_{ij},A)\,,
\end{equation*}
where~$A$ runs over the unital full matrix subalgebras. For each~$\lambda>0$ the finitely many moment conditions of Corollary~\ref{finite} hold on a~$\mathcal V$-large set. Under~{\rm (i)} the same is true of the inequalities~$\|\Phi_i(v_{ij})-v_{ij}\|_2<\delta$ for all~$j$. Under the Haagerup hypothesis the moments alone suffice. In either case~$\lim_{\mathcal V}d_i=0$. Choose a decreasing sequence of sets in~$\mathcal V$ with empty intersection. The first index at which~$i$ leaves these sets gives an integer~$r(i)\to_{\mathcal V}\infty$. Choose~$A_i$ within~$1/r(i)$ of the infimum. The tuples~$E_{A_i}(v_i)$ still represent the generators, so~$M\subset\prod_{\mathcal V}A_i$.

Suppose now that~$\mathcal V$ is countably complete. Intersect the moment conditions for all words and all tolerances~$1/m$,~$m\ge1$. On the resulting large set the moments agree exactly, so~$B_i=W^*(v_i)$ is isomorphic to~$M$ by the same GNS argument. Under~{\rm (i)} we can also intersect the generator tests for~$\Phi_i$ at all these tolerances. Each~$\Phi_i$ on this set fixes~$B_i$ pointwise by the multiplicative domain argument and normality. Its compact implementation is the identity on~$L^2(B_i)$, forcing~$B_i$ to be finite-dimensional.

Under the Haagerup hypothesis, restrict compact Markov approximations on~$N_i$ to~$B_i$ and compose with~$E_{B_i}$. The resulting compact Markov maps on~$B_i$ approximate the identity uniformly in~$2$-norm on the operator unit ball by property~(T)~\cite[Definition~14.2.1]{AP}. Their images of the ball are relatively compact in~$L^2$, so the ball itself is totally bounded in~$2$-norm. A diffuse factor contains a Haar unitary with pairwise orthogonal powers. Thus in both cases~$B_i$ is a matrix factor. Take~$A_i=B_i$ on the large set and the scalars elsewhere.
\end{proof}

\paragraph{The diagonal inclusion.}
Kunnawalkam Elayavalli proved the following assertion for~$L(\mathbb F_2)$ and observed that Problem~U.5 implies the general conjecture of Peterson~\cite[Theorem~C and Conjecture~1.2]{KE}. We give the deduction for arbitrary ultrafilters.

\begin{corollary}\label{diagonal}
Let~$N$ be a~$\II$ factor with the Haagerup approximation property and without property~$\Gamma$. For any ultrafilter~$\mathcal V$ on any set, no intermediate von Neumann algebra~$N\subset M\subset N^{\mathcal V}$ containing the diagonal copy of~$N$ has property~{\rm (T)}.
\end{corollary}
\begin{proof}
Suppose that~$M$ has property~(T). By the separability argument in Section~\ref{sec:corners},~$L^2(M)$ is separable even before we know that~$M$ is a factor. Its closed subspace~$L^2(N)$ is separable, so~$N$ has separable predual.

By the spectral gap characterization of non-$\Gamma$ factors~\cite[Theorem~15.2.4]{AP}, there are a finite set~$F\subset\U(N)$ and~$c>0$ such that
\begin{equation}\label{nongamma}
 c\|x-\tau(x)1\|_2\le\max_{v\in F}\|[v,x]\|_2\qquad(x\in N)\,.
\end{equation}
Passing~\eqref{nongamma} to the ultrapower gives~$N'\cap N^{\mathcal V}=\C1$. In particular~$M$ is a factor. By Corollaries~\ref{main} and~\ref{anyindex} we have~$M\subset\prod_{\mathcal V}A_i$ for full matrix subalgebras~$A_i\subset N$. For a minimal projection~$e_i\in A_i$, matrix units in~$A_i$ identify~$A_i'\cap N$ with the diffuse factor~$e_iNe_i$. Choose a trace-zero unitary~$z_i$ in this commutant. Then~$(z_i)_{\mathcal V}$ is a trace-zero unitary in~$M'\cap N^{\mathcal V}\subset N'\cap N^{\mathcal V}=\C1$, a contradiction.
\end{proof}

\end{document}